\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Exercise law at the largest American put premium near expiry},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91G20, 60G40, 60G44, 49Q22; JEL: G13, C61},
  pdfkeywords={American put, early exercise premium, martingale optimal transport, optimal stopping, stability}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{fall_end}{1.585}{%
  \ifstrequal{#1}{fall_start}{0.178}{%
  \ifstrequal{#1}{fall_switch}{0.708}{%
  \ifstrequal{#1}{horizon}{3.7614}{%
  \ifstrequal{#1}{mean}{0.1994}{%
  \ifstrequal{#1}{mean_percent}{19.9}{%
  \ifstrequal{#1}{premium_percent}{40.03}{%
  \ifstrequal{#1}{share_005}{0.356}{%
  \ifstrequal{#1}{share_01}{0.517}{%
  \ifstrequal{#1}{share_02}{0.677}{%
  \ifstrequal{#1}{share_05}{0.869}{%
  \ifstrequal{#1}{share_switch}{0.739}{%
  \ifstrequal{#1}{switch}{0.2659}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}%
}

\title[Exercise law at the largest American put premium...]{Exercise law at the largest American put premium near expiry}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}

\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/universal-exercise-law-american-puts-near-expiry}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Early exercise of an American put earns interest on the strike. European prices fix the law of the stock at each date but not how the dates are joined. Take a positive strike \(K\) equal to the spot, no dividends, a constant positive interest rate \(r\) and Black--Scholes prices with positive volatility for all European options. As the maturity \(T\) tends to zero, the largest early exercise premium over all martingale models with these prices is \(C+O(\sqrt T)\) times \(rKT\), the interest on the strike, where \(0.40030837<C<0.40030838\). Early exercise here means stopping before maturity with positive payoff. Its time divided by \(T\) has one limiting law for all models and exercise rules within \(o(T)\) of the largest premium. This explicit law does not depend on rate, volatility or strike and gives probability \(1/2\) to no early exercise. At shortfall \(\delta rKT\) the distribution function is within \(O((\delta+\sqrt T)^{1/2})\) of the limit, and the exponent \(1/2\) of \(\delta\) is sharp in the limiting Gaussian problem. Companion page and archive: \url{https://mathdiscoveries.org/results/universal-exercise-law-american-puts-near-expiry}.
\end{abstract}

\maketitle

\section{When is early exercise worth most?}
The holder of an American put may sell the stock for the strike at any time up to maturity. Selling early earns interest on the strike and gives up the chance that the stock recovers. What this right is worth depends on how likely a recovery is. European option prices do not settle that. At all strikes and maturities together they fix the law of the stock at each date, but not how the dates are joined.

We study the simplest such market. The strike equals the spot, there are no dividends, the interest rate is constant and every European price is the Black--Scholes price. We ask how much early exercise can be worth among all models with these prices, and when the holder exercises in the models where it is worth most.

As the maturity tends to zero, each question has one answer. The largest early exercise premium tends to about \val{premium_percent}\% of the interest on the strike. We count a stop as early exercise only if it comes before maturity with positive payoff. The time of any other stop can be changed to maturity at no cost, so it is not determined. Whichever models and exercise rules come within \(o(T)\) of the largest premium at maturity \(T\), the law of the counted exercise time, as a fraction of \(T\), tends to the same limit. In this limiting law half of the probability is no early exercise. The other half has a mean of \val{mean_percent}\% of the option's life, and more than half of it falls in the first tenth of the life. The law is explicit and does not depend on the interest rate, the volatility or the strike.

\subsection{The law}\label{sec:law}
Let \(\phi,\Phi\) be the standard normal density and distribution function. The law has three parameters \(a,b,c\). Put \(d=b-c\) and \(\gamma=e^{-2cd}\Phi(d-c)\).

\begin{theorem}[Parameters]\label{thm:C1}
The equations
\begin{equation}\label{eq:switch}
\begin{gathered}
 \Phi(-a)=\gamma,\qquad e^{(b^2-a^2)/2}=1+b(b-a),\\
 \phi(a)-\phi(b)=\frac{\gamma-\Phi(-b)}d+2\bigl(c\gamma-\phi(b)\bigr)
\end{gathered}
\end{equation}
have exactly one solution \((a,b,c)\) in the closed cube of radius \(10^{-11}\) in the maximum norm around
\[
\begin{aligned}
 (&0.333018772666695,\ 1.372764011339297,\\
  &0.345949399965066).
\end{aligned}
\]
\end{theorem}

From now on \((a,b,c)\) is this solution, so \(d\approx1.0268\). For \(0\le u\le a\) let \(\eta(u)\) be the root \(v>1\) of
\begin{equation}\label{eq:tangent}
 e^{(v^2-u^2)/2}=1+v(v-u),
\end{equation}
and define
\[
\begin{gathered}
 h(u)=2\Bigl(\eta(u)+\frac1{\eta(u)}-u\Bigr),\\
 t(u)=\exp\int_u^a h(x)\,dx,\qquad S=t(0).
\end{gathered}
\]
Here \(S\approx\val{horizon}\). Write \(u(t)\) for the inverse of \(t(u)\), and set \(F(0)=0\) and
\begin{equation}\label{eq:F}
 F(t/S)=\begin{cases}
 e^{-2cd}\,\Phi\bigl(d\sqrt t-c/\sqrt t\bigr),&0<t\le1,\\
 \Phi(-u(t)),&1\le t\le S.
 \end{cases}
\end{equation}

\begin{theorem}[The law is well defined]\label{thm:C2}
For \(0\le u\le a\) equation \eqref{eq:tangent} has exactly one root \(v>1\). The function \(h\) is continuous, and \(t(u)\) is a decreasing bijection from \([0,a]\) to \([1,S]\). The two formulas in \eqref{eq:F} agree at \(t=1\), and \(F\) is continuous and nondecreasing on \([0,1]\) with \(F(0)=0\) and \(F(1)=1/2\).
\end{theorem}

So \(F\) is the distribution function on \([0,1]\) of a law on \([0,1]\cup\{\infty\}\) that gives mass \(1/2\) to infinity. Infinity stands for no early exercise. Put
\begin{equation}\label{eq:C}
 C=\frac12-\frac1S\Bigl(\frac{\phi(a)-\phi(b)}{2d}+\int_0^a t(u)\phi(u)\,du\Bigr).
\end{equation}

\subsection{The Gaussian problem}
For a short maturity \(T\) and volatility \(\sigma\) the stock moves by a relative amount of order \(\sigma\sqrt T\), and the interest on a unit strike is only about \(rT\). A holder who exercises when a fraction \(s\) of the life has passed gains interest for the remaining fraction \(1-s\) and gives up the call, that is, the chance to end above the strike. If the probability that a path is exercised early with positive payoff and then ends above the strike stays bounded below as \(T\to0\), the calls given up cost an amount of order \(\sqrt T\) on average over all paths, more than all the interest. For a positive premium this probability must therefore tend to zero. In the limit we require that the price stays at or below its starting level after exercise. This leads to the following problem.

Filtrations satisfy the usual conditions and may carry information beyond the price. Martingales have right-continuous paths with left limits. Call \((W,\rho)\) admissible if \(W\) is a martingale on \([0,1]\) with \(W_s\sim N(0,s)\) for every \(s\), and \(\rho\) is a stopping time in \([0,1]\cup\{\infty\}\) such that almost surely, when \(\rho\le1\),
\[
 W_s\le0\quad\text{for all }s\in[\rho,1].
\]
Its reward is \(J=E[(1-\rho)^+]\), with reward zero at infinity.

\begin{theorem}[Largest reward]\label{thm:C3}
Over all admissible pairs,
\[
 \sup J=\max J=C=\int_0^1F(s)\,ds,
\]
and \(0.40030837<C<0.40030838\). There is a maximiser with \(P(\rho\le s)=F(s)\) for all \(0\le s\le1\).
\end{theorem}

\begin{theorem}[Sharp stability]\label{thm:C4}
There is a finite constant \(A_0\) such that every admissible pair satisfies
\[
 \sup_{0\le s\le1}|P(\rho\le s)-F(s)|\le A_0\sqrt{C-J}.
\]
For no exponent \(\beta>1/2\) does such a bound hold with \((C-J)^\beta\) and a finite constant. Every maximiser has \(P(\rho\le s)=F(s)\) on \([0,1]\) and \(P(\rho=\infty)=1/2\).
\end{theorem}

We claim uniqueness for the law of \(\rho\) only, not for \(W\).

\subsection{The American put}
Fix \(r,\sigma,K>0\). For \(T>0\) a calibrated model is a nonnegative martingale \(X\) on \([0,T]\) with
\[
 X_t\sim K\exp(\sigma\sqrt t\,Z-\sigma^2t/2),\qquad Z\sim N(0,1),
\]
for every \(0\le t\le T\), so \(X_0=K\). It is the discounted stock price. These one-time laws are equivalent to the Black--Scholes prices of all European options with maturities up to \(T\). A put with strike \(K\) exercised at a stopping time \(\tau\le T\) has the gain over the European put
\[
 G_T=E(Ke^{-r\tau}-X_\tau)^+-E(Ke^{-rT}-X_T)^+ .
\]
Let \(e_{\rm high}(T)\) be the supremum of \(G_T\) over all calibrated models and stopping times. Only exercise before maturity with positive payoff counts as early:
\[
 F_T(s)=P\bigl(\tau\le Ts,\ \tau<T,\ X_\tau<Ke^{-r\tau}\bigr).
\]

\begin{theorem}[Largest premium and its exercise law]\label{thm:C7}
For every \(T>0\) calibrated models exist and their gains are bounded above. There are \(A_1,T_0>0\), depending only on \(r,\sigma,K\), such that for all \(0<T<T_0\)
\begin{equation}\label{eq:rate}
 \Bigl|\frac{e_{\rm high}(T)}{rKT}-C\Bigr|\le A_1\sqrt T,
\end{equation}
and for every calibrated model and every stopping time \(\tau\le T\)
\begin{equation}\label{eq:stable}
 \sup_{0\le s\le1}|F_T(s)-F(s)|\le A_1\Bigl(\frac{e_{\rm high}(T)-G_T}{rKT}+\sqrt T\Bigr)^{1/2}.
\end{equation}
Consequently, if \(T_n\to0\) and the gains \(G_{T_n}\) of some models and stopping times satisfy \(e_{\rm high}(T_n)-G_{T_n}=o(T_n)\), then \(F_{T_n}\to F\) uniformly on \([0,1]\) and the probability of no early exercise tends to \(1/2\). Also \(e_{\rm high}(T)/(K(1-e^{-rT}))\to C\) as \(T\downarrow0\).
\end{theorem}

\subsection{What the law says}
The quantity \(K(1-e^{-rT})\) is the discounted interest on the strike, and it bounds the early exercise premium of every put without dividends \cite{suzhang}. Calibration to all Black--Scholes prices leaves the fraction \(C\) of this bound.

Since \(\int_0^1F=C\) and \(F(1)=1/2\), the mean exercise time given early exercise is \(1-2C\approx\val{mean}\) in the limiting law. The two formulas in \eqref{eq:F} meet at \(s=1/S\approx\val{switch}\). Table~\ref{tab:F} gives the share \(2F(s)\) of all early exercise that has occurred by the fraction \(s\) of the life.

\begin{table}[ht]\papertablefit{1}
\centering
\caption{Share of early exercise that has occurred by the fraction \(s\) of the life in the limiting law. The entries are rounded from certified intervals.}\label{tab:F}
\begin{tabular}{@{}lccccc@{}}
\toprule
\(s\)&0.05&0.1&0.2&\(1/S\)&0.5\\
\midrule
\(2F(s)\)&\val{share_005}&\val{share_01}&\val{share_02}&\val{share_switch}&\val{share_05}\\
\bottomrule
\end{tabular}
\end{table}

In the maximiser that we construct for the Gaussian problem, exercise takes place when \(W\) falls below a moving threshold. The size of this fall starts at \val{fall_start}, rises along a straight line to \val{fall_switch} at \(s=1/S\), and then follows a tangency condition up to \val{fall_end} at \(s=1\). So early in the life a small fall is enough, and later only a large one is. In the Black--Scholes model it is the other way round, since the critical price rises to the strike at maturity \cite{chen}. For the put, a fall of \(W\) by \(x\) corresponds to a fall of the discounted price by \(xK\sigma\sqrt T\) only to leading order. The transfer in Section~\ref{sec:lower} is not linear, and we do not determine an optimal exercise price at a fixed maturity. After exercise \(W\) must stay at or below its starting level and must still reproduce every Gaussian law together with the paths not exercised. This forces the exercised paths to spread out, and how fast they must do so decides \(F\).

\subsection{Earlier work}
Karbach \cite{karbach} determines the largest price of a put that can be exercised at finitely many dates, given the laws of the stock at these dates. For given probabilities of exercise at each date, consider the rule that exercises the lowest prices that have not exercised yet and then spreads the exercised paths as little as the laws allow. It gives the exercised paths the smallest call prices at every strike (Theorem~4.4 there). At these probabilities it is best for the payoff that pays the strike minus the price on early exercise even when this is negative, and the largest price of the put is the maximum of the resulting concave function over all probabilities (Theorem~4.5 there). At fixed probabilities another rule can be better for the put itself, where exercise above the strike pays zero. Section~5.1 there keeps the description of models by the laws of the exercised paths for general payoffs of linear growth. When the payoffs after the first date are convex, some best model still uses the least spreading (Theorem~5.1 there). Our maximiser has the same structure. New exercise takes the largest losses, and the redistribution of Section~\ref{sec:redis} is the least spreading that the Gaussian laws allow. On a finite set of dates the discounted puts of this paper satisfy Karbach's assumptions. What we add is exercise at all times under all one-time laws, with the limiting value, the exercise law, its uniqueness and its stability.

Hobson and Neuberger \cite{hn} study the largest price of American options over calibrated models. In their example with option prices at all strikes and maturities (Section~5.3 there) the best model reveals information that the price does not show. For two exercise dates, Hobson and Norgilas solve the American put when the law at the first date has no atoms \cite{hnput}, and convex payoffs under structural assumptions on the two laws \cite{hnbermudan}. Lim \cite{lim} shows under his assumptions that every optimal exercise decision is nonrandomised. Guo and Ob{\l}\'oj \cite{go} prove duality with superhedging in continuous time. Bayraktar, Cox and Stoev \cite{bcs} treat stopping rewards when only the terminal law is given. Liu \cite{liu} compares the upper price with its value over Markov models, and Misirpashayev \cite{mis} treats the lower bound, both for finitely many dates.

For embedding problems with all one-time laws prescribed, K\"allblad, Tan and Touzi \cite{ktt} solve, under technical conditions, a problem whose reward depends on the running maximum, and Richard, Tan and Touzi \cite{rtt} pass to the limit in Root's solution. Br\"uckerhoff, Huesmann and Juillet \cite{bhj} construct shadow martingales, which are unique once a suitable splitting of the initial law is given. Here the initial law is a point, and the unknown is who exercises when.

Inside the Black--Scholes model the put near expiry is well understood. Mallier and Alobaidi \cite{ma} expand its price and its exercise boundary, and Chen and Chadam \cite{chen} prove expansions of the boundary. There the model is fixed, while here it varies.

\section{Loss coordinates and the plan}\label{sec:plan}
We stretch time to \([0,S]\) and measure losses. For an admissible pair put \(Y_t=-\sqrt S\,W_{t/S}\) and \(H_t=1_{\{S\rho\le t\}}\). Then \(Y_t\sim N(0,t)\), and \(H\) is an increasing adapted process with values 0 and 1. We call a path marked at time \(t\) if \(H_t=1\). Marked paths have \(Y\ge0\) from the marking on, and
\begin{equation}\label{eq:SJ}
 SJ=\int_0^SE H_t\,dt .
\end{equation}
At time zero \(N(0,0)\) is the point mass \(\delta_0\). For \(t>0\) let \(p_t(y)=\phi(y/\sqrt t)/\sqrt t\) be the density of \(Y_t\). It solves \(\partial_tp_t=p_t''/2\) for \(t>0\), where a prime on a density is a derivative in \(y\). For a finite measure \(\nu\) on the line with finite first moment write
\[
 \operatorname{call}_\nu(k)=\int(y-k)^+\,d\nu(y).
\]
Then \(\partial_t\operatorname{call}_{N(0,t)}(k)=p_t(k)/2\) for \(t>0\), and for \(0\le s\le v\)
\[
 \operatorname{call}_{N(0,v)}(k)-\operatorname{call}_{N(0,s)}(k)=\tfrac12\int_s^vp_t(k)\,dt .
\]
For two measures of equal mass and equal first moment, convex order \(\nu\le_{\rm cx}\nu'\) means \(\operatorname{call}_\nu\le\operatorname{call}_{\nu'}\) at every strike. By Strassen's theorem \cite{strassen,lv} this holds exactly when a martingale step leads from \(\nu\) to \(\nu'\).

We look for the law \(\alpha_t\) of \(Y_t\) on the marked paths. Two constraints matter. First, the marked law is at most the full law, so \(\alpha_t\le p_t\,dy\) for \(t>0\). Second, the old marked paths can only spread out in convex order. New marks should be given to large losses, because these can be kept above zero at least cost. This suggests a moving threshold \(R(t)\) above which every path is marked.

As the threshold moves up, let the marked density that it leaves behind stay as it is. For a while this works. But at fixed \(y\) the Gaussian density \(p_t(y)\) decreases in \(t\) once \(0\le y<\sqrt t\), and at some time it falls below the density left behind at some levels. The surplus must then move. We spread it over the smallest interval on which the full density \(p_t\) can absorb it with the same mass and first moment. We take a straight line \(R(t)=c+dt\) at first and choose \(c,d\) such that at \(t=1\) the right end of this interval meets the threshold and the chord of \(p_1\) over the interval is tangent there. These are the equations \eqref{eq:switch}. From then on the marked law is exactly the tail of \(p_t\) above a falling level \(L(t)\), and \(L(S)=0\).

Section~\ref{sec:dual} proves optimality with a convex function \(V(t,\cdot)\) that is affine on the interval of redistribution and vanishes above \(R(t)\). This also explains the straight line. Before time 1, \(V(t,y)=(t-\psi(y))^+\) with an increasing function \(\psi\). For \(c\le y\le b\) the value \(\psi(y)=(y-c)/d\) is the time at which the threshold passes \(y\). The same formula defines \(\psi(y)\) for all \(y\ge a\), although the threshold never passes a point below \(c\). Below \(a\) the function comes from the later phase. The interval of redistribution lies in \([a,b]\), so \(V(t,\cdot)\) is affine there. The slack in the resulting inequality controls every other admissible pair (Section~\ref{sec:stab}). Sections~\ref{sec:upper} and~\ref{sec:lower} carry both bounds over to the exact lognormal laws. Section~\ref{sec:arith} contains the finite computations.

\section{The threshold and the early density}\label{sec:curves}

\medskip\noindent\textbf{Root lemma.} {\itshape For \(0\le u<1\) equation \eqref{eq:tangent} has exactly one root \(v=\eta(u)>1\). It satisfies \(uv<1\) and
\begin{equation}\label{eq:etap}
 \eta'(u)=\frac{uv-1}{v^2-1}<0 .
\end{equation}}
\begin{proof}
Let \(\delta(v)=(v^2-u^2)/2-\log(1+v(v-u))\). At \(v=1\) it equals \(x-x^2/2-\log(1+x)\) with \(x=1-u>0\). This vanishes at \(x=0\) and has derivative \(-x^2/(1+x)\), so \(\delta(1)<0\). For \(v>1\),
\[
 \delta'(v)=\frac{(v-u)(v^2-1)}{1+v(v-u)}>0,
\]
and \(\delta\to\infty\). This gives the root. For \(u>0\) and \(w=u^{-2}>1\) we get \(\delta(1/u)=(w-1/w)/2-\log w>0\), so \(v<1/u\). Implicit differentiation gives \eqref{eq:etap}.
\end{proof}

Equation \eqref{eq:tangent} says that the line tangent to \(\phi\) at \(v\) meets the graph of \(\phi\) at \(u\). In particular \(\eta(a)=b\) by \eqref{eq:switch}. Since \(h>0\), the function \(t(u)\) decreases from \(S\) to 1 on \([0,a]\). Set
\[
\begin{aligned}
 R(t)&=\begin{cases}c+dt,&0\le t\le1,\\ \sqrt t\,\eta(u(t)),&1\le t\le S,\end{cases}\\
 L(t)&=\sqrt t\,u(t),\qquad 1\le t\le S.
\end{aligned}
\]
Then \(R\) is continuous and increasing, and \(R(t)>\sqrt t\). On \([0,1]\) the last claim follows from \(4cd>1\). For \(t\ge1\) the line tangent to \(p_t\) at \(R(t)\) meets the graph of \(p_t\) at \(L(t)\).

\emph{Chord test.} Let \(0\le x<\sqrt t\) and \(x<z\le\sqrt t\,\eta(x/\sqrt t)\). Then \(p_t\) lies strictly above its chord inside \((x,z)\), and the chord slope is less than \(p_t'(x)\). Indeed, \(p_t\) is strictly concave on \([0,\sqrt t]\) and strictly convex above \(\sqrt t\). If \(z>\sqrt t\), the sign of \(\delta\) shows that the tangent at \(z\) is at least \(p_t(x)\) at \(x\), so the chord slope is at least \(p_t'(z)\). Hence \(p_t\) minus the chord is positive to the left of \(z\) on the convex part, and by concavity on the rest.

\subsection{The density left behind}
The threshold \(c+dt\) passes \(y>c\) at time \((y-c)/d\). The density left behind is therefore
\[
 q(y)=p_{(y-c)/d}(y)\quad(y>c),\qquad q(y)=0\quad(y\le c).
\]
For \(0<t\le1\) consider the measure on \((0,\infty)\) with density \(q\) up to \(R(t)\) and \(p_t\) above. Both agree at \(R(t)\), so its time derivative is
\begin{equation}\label{eq:entry}
 J_t(y)=1_{\{y>R(t)\}}\,p_t''(y)/2\ \ge0 .
\end{equation}
This is the rate of new marks. We use the same formula for \(1<t\le S\). For \(0<t\le1\) put \(D_t=p_t-q\) on \([0,R(t)]\) and
\begin{equation}\label{eq:MQ}
\begin{aligned}
 M(t,x)&=\int_x^{R(t)}D_t(y)\,dy,\\
 Q(t,x)&=\int_x^{R(t)}(y-x)D_t(y)\,dy .
\end{aligned}
\end{equation}

\medskip\noindent\textbf{Mass lemma.} {\itshape For \(0<t\le1\) let \(z=d\sqrt t+c/\sqrt t\), \(w=d\sqrt t-c/\sqrt t\) and \(\gamma_t=e^{-2cd}\Phi(w)\). Then
\begin{equation}\label{eq:PN}
\begin{aligned}
 P_t&:=\int_c^{R(t)}q=\gamma_t-\Phi(-z),\\
 N_t&:=\int_c^{R(t)}yq(y)\,dy=\frac{P_t}d+2\bigl(c\gamma_t-\sqrt t\,\phi(z)\bigr).
\end{aligned}
\end{equation}
The equations \eqref{eq:switch} say exactly that
\begin{equation}\label{eq:close}
 M(1,a)=Q(1,a)=0,\qquad b=\eta(a).
\end{equation}}
\begin{proof}
Since \(\phi(z)=e^{-2cd}\phi(w)\), differentiation gives \(\gamma_t'=R(t)p_t(R(t))/(2t)\), and the right sides of \eqref{eq:PN} have the derivatives \(d\,p_t(R(t))\) and \(d\,R(t)p_t(R(t))\). These are the derivatives of the integrals, and everything vanishes as \(t\downarrow0\). At \(t=1\) we have \(z=b\) and \(\gamma_1=\gamma\). Because \(a<c\), \(M(1,a)=\Phi(b)-\Phi(a)-P_1\), which is zero exactly when \(\Phi(-a)=\gamma\). Given this, \(Q(1,a)=\phi(a)-\phi(b)-N_1\).
\end{proof}

\subsection{Where the density left behind is too large}

\medskip\noindent\textbf{Deficit lemma.} {\itshape For \(0<t\le1\) the set \(\{D_t<0\}\) in \((0,R(t))\) is empty or one interval \((l_t,r_t)\) with \(c<l_t<r_t<\sqrt t\). It grows with \(t\). It is empty for \(t\le0.4\), where \(D_t>0\) on \([0,R(t))\), and it is not empty at \(t=1\).}
\begin{proof}
For \(y=c+dtw\) with \(0<w<1\), \(D_t(y)<0\) means
\[
 \frac c{\sqrt t}+d\sqrt t\,w<f(w),\qquad f(w)=\sqrt{\frac{-w\log w}{1-w}} .
\]
Here \(f^2(w)=\int_0^1w/(w+(1-w)s)\,ds\) is strictly concave, hence so is \(f\), with limits 0 and 1 at the ends. The line on the left is larger at both ends, since \(c>0\) and \(R(t)>\sqrt t\). So the set is empty or one interval. On it \(y/\sqrt t<f(w)<1\). At fixed \(y\) with \(0\le y<\sqrt t\) the density \(p_t(y)\) decreases in \(t\), so a deficit persists. For \(t\le0.4\) the tangent to \(f\) at \(w=1/3\) is below 0.524 at \(w=0\) and below 1.180 at \(w=1\). The line is at least \(c/\sqrt{0.4}>0.546\) at \(w=0\) and at least \(2\sqrt{cd}>1.19\) at \(w=1\). At \(t=1\), \(D_1>0\) near \(a\) and \(M(1,a)=0\) force negative values.
\end{proof}

The surplus will be moved to both sides of the deficit. The next lemma says that there is enough room.

\medskip\noindent\textbf{Room lemma.} {\itshape For \(0<t\le1\) and \(0<x\le R(t)\), \(\int_0^xD_t>0\). For \(0<t<1\) and \(0\le x<R(t)\), \(Q(t,x)>0\).}
\begin{proof}
At fixed \(x\) the integral \(\int_0^xp_t\) is smallest at \(t=1\). For \(x\le c\) the first claim is clear. On each of \([c,0.6]\), \([0.6,0.8]\), \([0.8,b]\) the Gaussian integral up to the left end exceeds the integral of \(q\) up to the right end (Section~\ref{sec:arith}).

For \(t\le0.4\) the second claim follows from the deficit lemma. Fix \(x\) and let \(t\) run over the part of \([0.4,1]\) with \(R(t)\ge x\). At its start \(Q\ge0\). At \(t=1\) also \(Q(1,x)\ge0\): by \eqref{eq:close}, \(D_1\) has the signs \(+,-,+\) on \([a,b]\) and zero mass and first moment there. So \(Q(1,x)=\int_a^x(x-y)D_1(y)\,dy\ge0\) on the first piece, \(Q(1,x)\ge0\) on the last by definition, and \(Q(1,\cdot)\) is concave between. For \(x<a\), \(D_1=p_1>0\) on \([x,a]\) and \eqref{eq:close} give the claim.

Suppose \(Q\le0\) somewhere with \(0.4<t<1\) and \(x<R(t)\). Then for this \(x\) there is an interior minimum in \(t\) with \(Q\le0\), and there
\begin{equation}\label{eq:Qt}
\begin{aligned}
 0=2\partial_tQ(t,x)={}&p_t(x)-p_t(R(t))\\
 &-p_t'(R(t))(x-R(t)),
\end{aligned}
\end{equation}
by the heat equation and \(D_t(R(t))=0\). So the tangent at \(R(t)\) meets \(p_t\) at \(x\), which means
\[
 x=x_0(t):=\sqrt t\,\eta^{-1}\bigl(R(t)/\sqrt t\bigr).
\]
On \([0.4,1]\) the ratio \(R(t)/\sqrt t\) increases from above 1 to \(b\), so \(x_0(t)\) is defined. Section~\ref{sec:arith} proves \(Q(t,x_0(t))>0\) for \(0.4\le t<1\), a contradiction.
\end{proof}

\section{Redistribution}\label{sec:redis}

\medskip\noindent\textbf{Interval lemma.} {\itshape Let \(t<1\) with a deficit \((l_t,r_t)\). There is exactly one pair \(0<A(t)<l_t<r_t<B(t)<R(t)\) with
\begin{equation}\label{eq:balance}
 \int_{A(t)}^{B(t)}D_t(y)\,dy=\int_{A(t)}^{B(t)}y\,D_t(y)\,dy=0 .
\end{equation}
At \(t=1\) the pair is \((a,b)\), with \(b=R(1)\). As \(t\) increases, \(A\) decreases and \(B\) increases, both continuously differentiable before time 1, and they tend to \(a,b\) as \(t\uparrow1\). At the first deficit they start from a common point below \(\sqrt t\). Moreover \(B(t)<\sqrt t\,\eta(A(t)/\sqrt t)\) for \(t<1\).}
\begin{proof}
Take positive mass equal to the deficit from intervals immediately to the left and right of \((l_t,r_t)\). By the room lemma the left side alone can supply it. If it does, the signed first moment of \(D_t\) over the resulting interval is negative. Moving the supply to the right increases the moment strictly and continuously. If the right side can supply everything, the moment ends positive. If it runs out at \(R(t)\) first, the moment there equals \(Q(t,A)>0\) for the balancing left end \(A\). So there is exactly one zero. At \(t=1\) the same argument and \eqref{eq:close} give \((a,b)\).

The densities \(D_t(A),D_t(B)\) are positive, so the implicit function theorem gives differentiable ends. Limits at \(t=1\) follow from compactness and uniqueness. When the deficit first appears, \(f\) touches the line in the proof of the deficit lemma at one interior point, the mass to be moved tends to zero, and \(D_t\) has no interval of zeros. So both ends start at the contact point.

Let \(\kappa=(p_t(B)-p_t(A))/(B-A)\) be the slope of the chord. Differentiating \eqref{eq:balance} with the weights \(B-y\) and \(y-A\) gives
\begin{equation}\label{eq:ends}
\begin{aligned}
 -A'D_t(A)&=\tfrac12\bigl(p_t'(A)-\kappa\bigr),\\
 B'D_t(B)&=\tfrac12\bigl(\kappa-p_t'(B)\bigr).
\end{aligned}
\end{equation}
At the start \(B<\sqrt t\,\eta(A/\sqrt t)\), because both ends are below \(\sqrt t\). While this holds, the chord test gives \(A'<0<B'\). At a first equality before time 1 the chord is tangent at \(B\), so \(B'=0\) and \(A'<0\). But then \(\sqrt t\,\eta(A/\sqrt t)\) has strictly positive derivative, because \(A/\sqrt t\) decreases and \(\eta\) is decreasing. A quantity below it cannot reach it with derivative zero. So there is no first equality.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/curves.png}
\caption{The construction in loss coordinates. Paths above the threshold \(R\) are marked. In the shaded region marked paths are spread out. It is bounded by \(A,B\) before time 1 and by \(L,R\) after it. Above \(L\) every path is marked after time 1.}\label{fig:curves}
\end{figure}

Now define the marked laws. All of them vanish on \((-\infty,0)\), and \(\alpha_0=0\).
\begin{itemize}
\item For \(0<t\le1\), \(\alpha_t\) has density \(q\) on \((0,R(t))\) and \(p_t\) above \(R(t)\), except that it has density \(p_t\) on \([A(t),B(t)]\) when there is a deficit.
\item For \(1\le t\le S\), \(\alpha_t\) has density \(p_t\) on \((L(t),\infty)\) and zero below.
\end{itemize}
Both definitions agree at \(t=1\), since \(a<c\). Let \(U_t(y)\) be half the difference between \(p_t(y)\) and its chord over the interval of redistribution, and zero outside. This interval is \([A(t),B(t)]\) for \(t\le1\) and \([L(t),R(t)]\) for \(t\ge1\). When there is no deficit it is empty and \(U_t=0\). Figure~\ref{fig:curves} shows these curves.

\medskip\noindent\textbf{Evolution lemma.} {\itshape For \(0<t\le S\),
\begin{equation}\label{eq:alpha}
 0\le\alpha_t\le p_t\,dy,\qquad \alpha_t(\mathbb R)=F(t/S)=:m_*(t),
\end{equation}
\(0\le U_t\le p_t/2\), and in the sense of distributions
\begin{equation}\label{eq:evolve}
 \partial_t\alpha_t=J_t\,dy+\partial_{yy}U_t .
\end{equation}
For \(0\le s\le v\le S\) and every strike \(k\),
\begin{equation}\label{eq:calls}
\begin{aligned}
 \operatorname{call}_{\alpha_v}(k)-\operatorname{call}_{\alpha_s}(k)={}&\int_s^v\operatorname{call}_{J_t}(k)\,dt\\&+\int_s^vU_t(k)\,dt .
\end{aligned}
\end{equation}
The function \(m_*\) is continuously differentiable with \(m_*'(t)=-p_t'(R(t))/2>0\) for \(0<t\le S\), and \(m_*'(t)\to0\) as \(t\downarrow0\).}
\begin{proof}
The bounds on \(\alpha_t\) hold by construction. The mass for \(t\le1\) is \(P_t+\Phi(-z)=\gamma_t\) by \eqref{eq:PN} and \eqref{eq:balance}, and \(\Phi(-u(t))\) for \(t\ge1\). The bounds on \(U_t\) follow from the chord test and because the chord is positive.

Before time 1 the density on \((A,B)\) changes at rate \(p_t''/2=U_t''\), and the jumps of \(U_t'\) at \(A,B\) match the boundary terms by \eqref{eq:ends}. After time 1 the chord is the tangent at \(R\), so \(U_t'\) has no jump there. At \(L\) we use \(tu'(t)=-1/h(u)\). With \(v=\eta(u)\) and \eqref{eq:tangent},
\begin{equation}\label{eq:Lp}
\begin{aligned}
 L'(t)&=\frac{u-2/h(u)}{2\sqrt t}
      =\frac{p_t'(R)-p_t'(L)}{2p_t(L)}<0,\\
 u-\frac2{h(u)}&=\frac{(v-u)(uv-1)}{1+v(v-u)} .
\end{aligned}
\end{equation}
This is the boundary term at \(L\), so \eqref{eq:evolve} holds on both phases. The measures and their first moments are continuous in time, \(p_t/2\) is at most \(\phi(0)/(2\sqrt t)\), and \(J_t\) is integrable with weight \(1+|y|\) because \(R\ge c\) near time zero. Testing \eqref{eq:evolve} with smooth approximations of \((y-k)^+\) gives \eqref{eq:calls}. The mass changes at rate \(\int J_t=-p_t'(R(t))/2\).
\end{proof}

\section{A martingale with these marked laws}\label{sec:real}

\medskip\noindent\textbf{Construction lemma.} {\itshape There is an admissible pair with \(P(\rho\le s)=F(s)\) for \(0\le s\le1\). Its reward is \(\int_0^1F\).}
\begin{proof}
\emph{One step.} Let \(\mu_t=N(0,t)\), so \(\mu_0=\delta_0\). For a step \([s,v]\) put
\[
 \beta=\alpha_v-\int_s^vJ_t\,dy\,dt .
\]
This is the law at time \(v\) that the paths marked by time \(s\) should have. It is nonnegative when the step is short enough. Before time 1 and outside \([A,B]\) this follows from \eqref{eq:entry}, since the density at time \(v\) is the integral of all entries up to \(v\). On \([A(v),B(v)]\) the density is \(p_v\), which is bounded below for \(0.4\le v\le1\) and \(0\le y\le b\), while the subtracted term is uniformly small. After time 1 all entries lie above \(R(s)\ge b>L(v)\). Above \(R(v)\) the subtraction leaves \(p_s\), and between \(R(s)\) and \(R(v)\) the same compactness argument applies.

By \eqref{eq:evolve} the measures \(\alpha_s\) and \(\beta\) have equal mass and first moment. By \eqref{eq:calls} and \(0\le U_t\le p_t/2\), the call function increases from \(\alpha_s\) to \(\beta\) by an amount between zero and the increase from \(\mu_s\) to \(\mu_v\). Hence
\begin{equation}\label{eq:order}
 \alpha_s\le_{\rm cx}\beta,\qquad \mu_s-\alpha_s\le_{\rm cx}\mu_v-\beta .
\end{equation}
As in Karbach's finite construction (\cite{karbach}, Lemma~3.2), Strassen's theorem gives a martingale step for the marked paths and one for the unmarked paths. After the step, mark an unmarked path at \(y\) with probability equal to the density of \(\alpha_v-\beta\) with respect to \(\mu_v-\beta\). It lies in \([0,1]\) because \(0\le\beta\le\alpha_v\le\mu_v\). Marked paths stay marked. The marked law at time \(v\) is then \(\alpha_v\).

\emph{Limit.} Use nested partitions by repeated bisection of \([0,1]\) and \([1,S]\). On the countable set of all nodes, tightness and a diagonal argument give a limit law for the joint process of values and marks. The second moments are bounded, so the martingale identities tested with bounded continuous functions of finitely many past coordinates pass to the limit, and a monotone class argument gives them for the whole past. The marks stay increasing, and marked values stay nonnegative. By Doob's inequalities on the nested grids the limit has one-sided limits everywhere almost surely, and we take right limits before \(S\) and keep the pair at \(S\). At a node the value does not change, because the mean squared increment is the difference of the second moments. The mark does not change, because its probability \(m_*\) is continuous. So at the nodes all laws are the prescribed ones, and at the other times they are by weak continuity of \(\mu_t\) and \(\alpha_t\). The filtration at time \(t<S\) is the intersection of the completed node histories up to later nodes, and at \(S\) it is the completed history of all nodes. Both coordinates are adapted, the martingale property passes to this filtration by convergence in \(L^1\), and the usual conditions hold. By right continuity marked paths are nonnegative at all times after marking. The time of the first mark, or infinity if there is none, is a stopping time. Undoing the scaling gives the pair.
\end{proof}

The argument uses only the following facts. The full laws \(\mu_t\) are probability measures, weakly continuous in \(t\) with continuous second moments. The marked laws \(\alpha_t\) are weakly continuous in \(t\), vanish on \((-\infty,0)\) and satisfy \(\alpha_t\le\mu_t\). For each short step \([s,v]\) there is a measure \(\beta\) with \(0\le\beta\le\alpha_v\) and \eqref{eq:order}. Section~\ref{sec:lower} uses it again for other laws.

\section{A supporting convex function}\label{sec:dual}

\medskip\noindent\textbf{Slope lemma.} {\itshape On \([1,S]\) the derivative \(R'\) is positive and strictly decreasing, and \(R'(1+)<d\).}
\begin{proof}
For \(0\le u\le a\) we have \(1.37<v=\eta(u)<1.59\). Write \(j=\eta'(u)\) and \(q_1=v/2-j/h\). Then \(R'=q_1/\sqrt t>0\). We have \(h>3.3\), \(h'=2(j(1-v^{-2})-1)<0\) and
\[
 j'=\frac{v+uj-2vj^2}{v^2-1}\le\frac v{v^2-1}<1.6 .
\]
Hence \(q_1'+hq_1/2=hv/4-j'/h+jh'/h^2>0\). As \(du/dt=-1/(th)\), this says that \(R'\) decreases in \(t\). At \(u=a\), \(v=b\) and \(|j|<0.62\), so \(q_1<0.88<d\).
\end{proof}

Let \(\lambda(t)=1/d\) for \(t\le1\) and
\begin{equation}\label{eq:lambda}
 \lambda'=\frac{1-\lambda R'}{R-L}\qquad(1\le t\le S).
\end{equation}
At \(t=1\), \(\lambda=1/d<1/R'\). Since \(1/R'\) increases strictly and \(\lambda'\) would vanish at a contact, \(\lambda<1/R'\) throughout, and \(\lambda\) increases. Define \(\psi\) on \([0,a]\) by
\[
 \psi(L(t))=t-\lambda(t)\bigl(R(t)-L(t)\bigr),\qquad 1\le t\le S.
\]
By \eqref{eq:lambda}, \(\psi'(L(t))=\lambda(t)\). Extend \(\psi\) by \((y-c)/d\) for \(y\ge a\) and by its tangent at 0 for \(y<0\). This \(\psi\) is increasing, concave and continuously differentiable, with \(\psi(a)<0\). Now let
\begin{equation}\label{eq:V}
 V(t,y)=\begin{cases}
 (t-\psi(y))^+,&t\le1,\\
 t-\psi(y),&t\ge1,\ y\le L(t),\\
 \lambda(t)(R(t)-y)^+,&t\ge1,\ y\ge L(t).
 \end{cases}
\end{equation}
Values and slopes match at \(L(t)\), and both definitions agree at \(t=1\). For each \(t\) the function \(V(t,\cdot)\) is nonnegative, convex and Lipschitz, vanishes for \(y\ge R(t)\) and is affine on the interval of redistribution. Its kink at \(R(t)\) has size \(\lambda(t)\ge1/d\), so \(V(t,y)-d^{-1}(y-R(t))^+\) is still convex.

Let \(g=1-\partial_tV\), away from the curves where \(V\) has kinks in time. It equals 1 above \(R(t)\). Before time 1 it is zero below \(R(t)\). After time 1 it is zero below \(L(t)\) and equals \(\lambda'(t)(y-L(t))\) between \(L(t)\) and \(R(t)\). So \(0\le g\le1\), and \(g(t,y)\) is nondecreasing in \(y\) and zero for \(y<0\).

\subsection{The inequality}
Let \(Y\) be a square-integrable martingale on \([0,S]\) whose laws at positive times have no atoms, and let \(H\) be an increasing adapted right-continuous mark with values 0 and 1. Put
\[
 m(t)=EH_t,\qquad n(t)=P\bigl(H_t=0,\ Y_t>R(t)\bigr).
\]
For a step \([s,v]\) of a partition \(\pi\) of \([0,S]\) put
\[
 Z_{sv}=E\bigl[H_s\bigl((Y_v-R(s))^+-(Y_s-R(s))^+\bigr)\bigr]\ge0 .
\]

\medskip\noindent\textbf{Dual lemma.} {\itshape Along every sequence of partitions with mesh tending to zero,
\begin{equation}\label{eq:dual}
\begin{aligned}
 \int_0^Sm\,dt&+\int_0^Sn\,dt+\frac1d\limsup_\pi\sum_\pi Z_{sv}\\
 &\le E[H_SV(S,Y_S)]+\int_0^SE\,g(t,Y_t)\,dt .
\end{aligned}
\end{equation}
For admissible pairs the right side is at most \(\int_0^Sm_*\,dt=SC\). In particular \(J\le C\).}
\begin{proof}
By Jensen's inequality for the convex function \(V(s,y)-d^{-1}(y-R(s))^+\) on the paths marked at \(s\),
\[
\begin{aligned}
 E&[H_sV(v,Y_v)]-E[H_sV(s,Y_s)]\\
 &\ge d^{-1}Z_{sv}+E[H_s(V(v,Y_v)-V(s,Y_v))].
\end{aligned}
\]
New marks add nonnegative terms, because \(V\ge0\). Sum over the partition. Almost every time is a continuity time of the path, and at almost every time \(Y_t\) is not on one of the curves. By bounded convergence the time changes sum to \(\int_0^SE[H_t(1-g(t,Y_t))]dt\) in the limit. Finally
\[
 E[H_tg]\le E\,g(t,Y_t)-n(t),
\]
since \(g=1\) above \(R(t)\). This gives \eqref{eq:dual}.

For an admissible pair marked paths are nonnegative at \(S\), so the right side of \eqref{eq:dual} is at most
\[
 D_*=\int_0^\infty V(S,y)p_S(y)\,dy+\int_0^S\!\!\int g(t,y)p_t(y)\,dy\,dt .
\]
We show \(D_*=\int_0^Sm_*\). By \eqref{eq:evolve},
\[
 \frac d{dt}\int V(t,y)\,d\alpha_t(y)=\int(1-g(t,y))\,d\alpha_t(y).
\]
Indeed new marks enter where \(V=0\), and \(\partial_{yy}U_t\) has zero mass and first moment on an interval where \(V\) is affine. The right side is bounded, so we may integrate over \([0,S]\). At \(t=S\) the whole positive half of the Gaussian law is marked, and \(\alpha_t\) has the full density \(p_t\) wherever \(g>0\). So \(\int V(S,\cdot)\,d\alpha_S=\int_0^Sm_*\,dt-\int_0^S\int g\,p_t\,dy\,dt\), which is the claim.

For the value, integrate by parts. From \(\gamma_t'=R(t)p_t(R(t))/(2t)=N_t'/(2dt)\) we get \(\int_0^1m_*=\gamma-N_1/(2d)\), and
\[
 \int_1^S\Phi(-u(t))\,dt=\frac S2-\Phi(-a)-\int_0^at(u)\phi(u)\,du .
\]
Since \(\gamma=\Phi(-a)\) and \(N_1=\phi(a)-\phi(b)\), the sum is \(SC\) by \eqref{eq:C}. By \eqref{eq:SJ}, \(SJ=\int_0^Sm\le SC\).
\end{proof}

The construction lemma and the dual lemma prove Theorem~\ref{thm:C3} except for the decimal bounds.

\section{Stability}\label{sec:stab}
We prove a bound that applies to Gaussian and to lognormal laws. Let \(\theta(t,k)=\partial_t\operatorname{call}_{\nu_t}(k)\), where \(\nu_t\) is the law of \(Y_t\). Fix \(\Lambda<\infty\), \(\epsilon\ge0\) and \(0<\Delta\le1\) with \(\epsilon\le\sqrt\Delta\). Suppose that \(\theta\) is continuous for \(0\le t\le S\), \(c\le k\le R(S)+1\), and that for \(0<z\le1\)
\begin{equation}\label{eq:reg}
\begin{aligned}
 \Bigl|\frac{\theta(t,R(t))-\theta(t,R(t)+z)}z&-m_*'(t)\Bigr|\\
 &\le\Lambda(z+\epsilon).
\end{aligned}
\end{equation}
Suppose also that, for every sequence of partitions with mesh tending to zero,
\begin{equation}\label{eq:slack}
\begin{gathered}
 \int_0^Sn\,dt+\limsup_\pi\sum_\pi Z_{sv}\le\Lambda\Delta,\\
 m(S)+n(S)\le\tfrac12+\Lambda\sqrt\Delta .
\end{gathered}
\end{equation}

\medskip\noindent\textbf{Stability lemma.} {\itshape Under \eqref{eq:reg} and \eqref{eq:slack}, \(\sup_t|m(t)-m_*(t)|\le\Lambda'\sqrt\Delta\), where \(\Lambda'\) depends only on \(\Lambda\), \(S\) and the curves \(R\) and \(L\).}
\begin{proof}
For \(0<z\le1\) let \(f_k(y)=(y-k)^+-(y-k-z)^+\), a call capped at \(z\). Consider a step \([s,v]\) and \(k=R(s)\). By Jensen's inequality at the strike \(k+z\), the marked part satisfies
\[
 E[H_vf_k(Y_v)]-E[H_sf_k(Y_s)]\le Z_{sv}+z\bigl(m(v)-m(s)\bigr).
\]
For the unmarked part let \(b(t,k)=E[(1-H_t)f_k(Y_t)]\). Sum \(b(v,R(s))-b(s,R(s))\) over a partition of \([l,h]\). It equals
\[
 b(h,R(h))-b(l,R(l))+\sum\bigl(b(v,R(s))-b(v,R(v))\bigr).
\]
Here \(b(h,R(h))\le zn(h)\) and \(b\ge0\). Raising the strike of \(f_k\) by \(x\) lowers it by at most \(x\), and only where \(y>k\). So the sum is at most
\begin{equation}\label{eq:unmarked}
 zn(h)+\sum\bigl(R(v)-R(s)\bigr)P\bigl(H_v=0,\ Y_v>R(s)\bigr).
\end{equation}
The last sum tends to \(\int_l^hR'n\,dt\), which is \(O(\Delta)\) by \eqref{eq:slack}. The two parts together give the change of \(Ef_k(Y)\). Divided by \(z\), its sum tends to the integral of the quotient in \eqref{eq:reg}. The \(Z_{sv}\) are nonnegative, so \eqref{eq:slack} also bounds their sum over \([l,h]\). Therefore
\begin{equation}\label{eq:incr}
\begin{aligned}
 m(h)-m(l)\ge{}&m_*(h)-m_*(l)-n(h)\\
 &-O(z+\epsilon+\Delta/z).
\end{aligned}
\end{equation}
Take \(z=\sqrt\Delta\). With \(h=S\), \(m_*(S)=1/2\) and the second line of \eqref{eq:slack} we get \(m(l)\le m_*(l)+O(\sqrt\Delta)\). With \(l=0\) we get \(m(h)\ge m_*(h)-n(h)-O(\sqrt\Delta)\). Average this over the interval of length \(\sqrt\Delta\) before a given time \(t\ge\sqrt\Delta\). Since \(m\) is nondecreasing, \(m_*\) is Lipschitz and \(\int n\le\Lambda\Delta\), it gives \(m(t)\ge m_*(t)-O(\sqrt\Delta)\). For \(t<\sqrt\Delta\) use \(m_*(0)=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C4}]
In the Gaussian case \(\theta(t,k)=p_t(k)/2\), which extends continuously by zero to \(t=0\) for \(k\ge c\) and has bounded derivatives in \(k\) up to order two there. As \(m_*'(t)=-p_t'(R(t))/2\), \eqref{eq:reg} holds with \(\epsilon=0\). By \eqref{eq:dual} the first line of \eqref{eq:slack} holds for every \(\Delta\ge C-J\). The events counted by \(m(S)\) and \(n(S)\) are disjoint parts of \(\{Y_S\ge0\}\), which gives the second line. The stability lemma with \(\Delta=C-J\), or \(\Delta\downarrow0\) if \(J=C\), proves the bound and the uniqueness of the law.

For the exponent, take the maximiser of the construction lemma and \(s_0\in(0,1)\). For small \(\delta>0\) postpone every stop in \([s_0,s_0+\delta)\) to \(s_0+\delta\). The result is still a stopping time, and the sign condition still holds. Since \(F'\) is continuous and positive near \(s_0\), the distribution function changes by an amount of order \(\delta\) just before \(s_0+\delta\). The reward falls by \(\int_{s_0}^{s_0+\delta}(F(s)-F(s_0))\,ds\), of order \(\delta^2\). So no exponent above \(1/2\) is possible.
\end{proof}

\section{The upper bound for the put}\label{sec:upper}
Now fix \(r,\sigma,K>0\) and a calibrated model with a stopping time \(\tau\). Constants in \(O(\cdot)\) depend only on \(r,\sigma,K\), and \(T\) is small. Put
\[
\begin{aligned}
 \epsilon&=\sigma\sqrt{T/S},\qquad Y_t=\frac{1-X_{Tt/S}/K}\epsilon,\\
 H_t&=1\{\tau\le Tt/S,\ \tau<T,\ X_\tau<Ke^{-r\tau}\}.
\end{aligned}
\]
Then \(m(t)=EH_t=F_T(t/S)\). Waiting until maturity instead of stopping without counted exercise does not lower the gain. On a counted exercise, put--call parity and optional sampling turn the gain into the interest \(K(e^{-r\tau}-e^{-rT})\) minus the call that is given up. Write \(y^-=\max(-y,0)\). As \(e^{-r\tau}-e^{-rT}\le r(T-\tau)\) and \((X_T/K-e^{-rT})^+\ge\epsilon Y_S^-\),
\begin{equation}\label{eq:gain}
 \frac{SG_T}{rKT}\le\int_0^Sm\,dt-\frac{S\epsilon}{rT}E[H_SY_S^-].
\end{equation}
Since \(\epsilon/T\) is of order \(1/\sqrt T\), a marked path that ends with \(Y_S<0\) is expensive.

\emph{Closeness of the laws.} For \(y<1/\epsilon\) put \(\ell(y)=-\log(1-\epsilon y)/\epsilon\). The law of \(Y_0\) is \(\nu_0=\delta_0\). For \(0<t\le S\) the law \(\nu_t\) of \(Y_t\) has upper tail and density
\begin{equation}\label{eq:logn}
\begin{aligned}
 P(Y_t>y)&=\Phi\Bigl(\frac{-\ell(y)+\epsilon t/2}{\sqrt t}\Bigr),\\
 p^\epsilon_t(y)&=\frac{\phi\bigl((\ell(y)-\epsilon t/2)/\sqrt t\bigr)}{\sqrt t\,(1-\epsilon y)},
\end{aligned}
\end{equation}
and no mass above \(1/\epsilon\). For \(y\ge0\) its tail differs from that of \(N(0,t)\) by \(O(\epsilon)\) uniformly in \(y\) and \(0<t\le S\), and at \(t=0\) the two laws agree. The shift \(\epsilon\sqrt t/2\) costs \(O(\epsilon)\). If \(\epsilon y\le1/2\), then \(0\le\ell(y)-y=O(\epsilon y^2)\) costs \(O(\epsilon y^2\phi(y/\sqrt t)/\sqrt t)=O(\epsilon)\). If \(\epsilon y>1/2\), both tails are \(O(\epsilon)\). The function \(g(t,\cdot)\) is monotone with values in \([0,1]\) and vanishes on the negative half-line. So \(E\,g(t,Y_t)\) differs from its Gaussian value by \(O(\epsilon)\). The same holds for \(1_{\{y\ge0\}}V(S,y)\), which has bounded variation.

Differentiating the lognormal call gives for \(0<t\le S\)
\begin{equation}\label{eq:theta}
 \theta(t,k)=\tfrac12(1-\epsilon k)^2p^\epsilon_t(k).
\end{equation}
On \([c,R(S)+1]\) the \(k\)-derivatives of \(\theta(t,k)\) and of \(p_t(k)/2\) differ by \(O(\epsilon)\) uniformly in \(0<t\le S\). Indeed, for small \(\epsilon\) the derivative of \eqref{eq:theta} once in \(k\) and once in \(\epsilon\) is at most a fixed polynomial in \(1/\sqrt t\) times \(\exp(-c^2/(8t))\) in absolute value, because \(\ell(k)-\epsilon t/2\ge c/2\) and the derivatives of \(\ell(k)\) in \(k\) and \(\epsilon\) are bounded. This is bounded for \(0<t\le S\). At \(\epsilon=0\) the right side of \eqref{eq:theta} is \(p_t(k)/2\), so the mean value theorem in \(\epsilon\) gives the claim. This gives \eqref{eq:reg} and the continuity of \(\theta\) at \(t=0\).

\emph{The bound.} For \(y<0\), \(V(S,y)=\lambda(S)(R(S)-y)\). The positive part of \(V(S,y)-S\epsilon y^-/(rT)\) on \(y<0\) is bounded and supported in an interval \([-O(\epsilon),0]\), so its expectation is \(O(\epsilon)\). We insert \eqref{eq:gain} into \eqref{eq:dual} and use \(D_*=SC\). The result is
\begin{equation}\label{eq:upper}
 \frac{SG_T}{rKT}+\int_0^Sn\,dt+\frac1d\limsup_\pi\sum_\pi Z_{sv}\le SC+O(\epsilon).
\end{equation}
In particular \(e_{\rm high}(T)/(rKT)\le C+O(\sqrt T)\).

\section{The lower bound for the put}\label{sec:lower}
We transfer the marked laws \(\alpha_t\) to lognormal laws. Let \(\omega=e^{-10\sqrt S\,\epsilon}\). For a measure \(\nu\) on \([0,\infty)\) let \(\mathcal T\nu\) be the image under \(y\mapsto y/(1+\epsilon y)\) of the measure \(\omega(1+\epsilon y)\,d\nu(y)\). If \(\nu\) has mass \(m\) and first moment \(m_1\), then \(\mathcal T\nu\) has mass \(\omega(m+\epsilon m_1)\) and first moment \(\omega m_1\). For \(y\ge0\),
\begin{equation}\label{eq:T}
 \operatorname{call}_{\mathcal T\nu}\Bigl(\frac y{1+\epsilon y}\Bigr)=\frac{\omega\operatorname{call}_\nu(y)}{1+\epsilon y}.
\end{equation}
So \(\mathcal T\) is linear and positive and preserves convex order between measures of equal mass and first moment.

\medskip\noindent\textbf{Domination lemma.} {\itshape For \(0<t\le S\) and \(0<\epsilon\le1/\sqrt S\), \(\mathcal T(p_t1_{y\ge0})\) is at most \(\nu_t\). At every strike \(y/(1+\epsilon y)\) with \(y\ge0\), \(\omega p_t(y)/(2(1+\epsilon y))\) is at most \(\theta(t,y/(1+\epsilon y))\).}
\begin{proof}
Let \(x=\log(1+\epsilon y)/\epsilon\) and
\[
 \chi=\frac{x^2-y^2}{2t}-\frac{\epsilon x}2+\frac{\epsilon^2t}8 .
\]
By \eqref{eq:logn} and \eqref{eq:theta} the two quotients are \(\omega(1+\epsilon y)^2e^\chi\) and \(\omega e^\chi\). We have \(y-x=\int_0^y\epsilon s/(1+\epsilon s)\,ds\ge\epsilon y^2/(2(1+\epsilon y))\). With \(\mathsf y=y/\sqrt S\), \(t\le S\) and \(\epsilon\sqrt S\le1\) this gives
\[
 \frac{2\epsilon x+\chi}{\epsilon\sqrt S}\le2\mathsf y-\frac{\mathsf y^3}{4(1+\mathsf y)}+\frac18\le9 .
\]
The last step is clear for \(\mathsf y\le1\). For \(\mathsf y>1\) use \(2\mathsf y-\mathsf y^2/8\le8\). The factor \(\omega\) outweighs this.
\end{proof}

Transfer \(\alpha_s,\beta,\alpha_v\) for each step of Section~\ref{sec:real}. By the domination lemma the transferred measures are at most \(\nu_s\) and \(\nu_v\). By \eqref{eq:T}, \eqref{eq:calls} and the second part of the lemma, the transferred call function of the old marked paths increases by at most the increase from \(\operatorname{call}_{\nu_s}\) to \(\operatorname{call}_{\nu_v}\). So both orders in \eqref{eq:order} hold with \(\nu\) in place of \(\mu\), and \(0\le\mathcal T\beta\le\mathcal T\alpha_v\). The measure \(\mathcal T\alpha_t\) vanishes on \((-\infty,0)\) and is weakly continuous in \(t\), because \(\alpha_t\) is and has continuous first moments. The laws \(\nu_t\) are weakly continuous, and \(\nu_t\) has the continuous second moment \((e^{\epsilon^2t}-1)/\epsilon^2\). The proof of the construction lemma gives a calibrated model with marked laws \(\mathcal T\alpha_t\).

Exercise at the time of the first mark if it comes before maturity, and otherwise at maturity. By parity the gain divided by \(rKT/S\) is at least
\[
 e^{-rT}\int_0^S(\mathcal T\alpha_t)(\mathbb R)\,dt-\frac S{rT}E\bigl[H_S(X_T/K-e^{-rT})^+\bigr].
\]
The integral is at least \(\omega SC\). On marked paths \(X_T\le K\), so the last term is at most \(S\,P(0\le Y_S\le(1-e^{-rT})/\epsilon)\). This is \(O(\epsilon)\), because \((1-e^{-rT})/\epsilon=O(\sqrt T)\) and the density of \(Y_S\) is bounded there. So \(e_{\rm high}(T)/(rKT)\ge C-O(\sqrt T)\).

\begin{proof}[Proof of Theorem~\ref{thm:C7}]
We have just constructed calibrated models for small \(T\). For every \(T\) the martingale \(X_t=K\exp(\sigma B_t-\sigma^2t/2)\) with a Brownian motion \(B\) is a calibrated model, and all gains are at most \(K\). Sections~\ref{sec:upper} and~\ref{sec:lower} prove \eqref{eq:rate}. For \eqref{eq:stable} let
\[
 \Delta=\frac{e_{\rm high}(T)-G_T}{rKT}+\sqrt T .
\]
If \(\Delta\) is not small, there is nothing to prove. Otherwise \(\epsilon=O(\Delta)\) and \(\epsilon\le\sqrt\Delta\) for small \(T\). By \eqref{eq:rate}, \(G_T\ge0\) and \eqref{eq:upper} gives the first line of \eqref{eq:slack}. By \eqref{eq:gain}, \(E[H_SY_S^-]=O(\epsilon)\). Marked paths with \(Y_S<-\sqrt\epsilon\) therefore have probability \(O(\sqrt\epsilon)\), and
\[
 m(S)+n(S)\le P(Y_S\ge-\sqrt\epsilon)+O(\sqrt\epsilon)\le\tfrac12+O(\sqrt\epsilon).
\]
This is the second line of \eqref{eq:slack}, and the stability lemma gives \eqref{eq:stable}. The statement on sequences follows. The last statement holds because \(K(1-e^{-rT})/(rKT)\to1\).
\end{proof}

\section{Finite computations}\label{sec:arith}
Four facts need a computation: the root of \eqref{eq:switch}, the slab inequalities and the sign of \(Q\) in the room lemma, and the decimals of \(C\). The script that accompanies this paper proves them with integer interval arithmetic in units of \(10^{-34}\), rounded outward. Exponentials and normal integrals come from power series with a bound on the remainder, and \(\pi\) from Machin's formula. Floating-point numbers only suggest where to look. The script also confirms \(4cd>1\), \(\eta(0)<1.59\) and the decimals in the proof of the deficit lemma, which can be checked by hand.

\emph{The root.} Let \(f\) be the left sides minus the right sides of \eqref{eq:switch}, in the order mass, first moment, tangency. There is an explicit \(3\times3\) matrix \(\mathsf P\) such that on the cube every absolute row sum of \(I-\mathsf Pf'\) is below 0.01 and at its centre \(\|\mathsf Pf\|_\infty<10^{-13}\). So \(x\mapsto x-\mathsf Pf(x)\) is a contraction of the cube into itself, and \(\mathsf P\) is invertible. This proves Theorem~\ref{thm:C1}. With the root lemma, \(\gamma=\Phi(-a)\), \(u(S)=0\) and the monotonicity of \(d\sqrt t-c/\sqrt t\), it also proves Theorem~\ref{thm:C2}.

\emph{Slabs.} For each slab \([l,h]\) in the room lemma the script checks \(\Phi(l)-\frac12>P_{(h-c)/d}\).

\emph{The sign of \(Q\).} Divide \([0.4,1]\) into 720 cells of length \(1/1200\). On each cell let \(v=R(t)/\sqrt t\), and enclose \(u=\eta^{-1}(v)\) between two points where \eqref{eq:tangent} has strict opposite signs. Along \(x_0(t)=\sqrt t\,u\),
\begin{equation}\label{eq:along}
\begin{aligned}
 \frac{dQ}{dt}&=-M\,x_0',\\
 \frac{dM}{dt}&=\frac{u\phi(u)-v\phi(v)}{2t}-D_t(x_0)\,x_0',\\
 x_0'&=\frac1{2\sqrt t}\Bigl(u+\frac{v^2-1}{uv-1}\Bigl(d\sqrt t-\frac c{\sqrt t}\Bigr)\Bigr).
\end{aligned}
\end{equation}
In every cell \(0.3<x_0<\sqrt t\), so \(|D_t(x_0)|\le1\), and the first term of \(dM/dt\) is below 1 in absolute value. For \(t\le0.95\) the values of \(M,Q\) at the middle of a cell and these derivative bounds give \(Q>0.000046\) on the whole cell. For \(0.95\le t<1\) the script checks \(x_0'<0\) and \(dM/dt>0\). As \(M=Q=0\) at \(t=1\), \(M\) is negative before, and \(Q\) decreases strictly to zero.

\emph{The value.} Divide \([0,a]\) into 8192 equal parts and enclose \(\eta(u)\) at every node by a strict sign change. Trapezoid sums give \(\int_u^ah\) and \(\int_0^at\phi\). From \eqref{eq:etap}, \(|h''|<40\) and \(|(t\phi)''|<100\), and these bound the errors of the sums. The resulting interval for \(C\) lies strictly between \(0.40030837\) and \(0.40030838\).

\section{Scope and verification}
The theorems describe the largest premium only. This paper does not cover the smallest calibrated premium or the premium in the Black--Scholes model itself. The strike equals the spot, and the volatility does not depend on strike or maturity. The model may use jumps and information beyond the price. The results are limits with error bounds of unspecified size, so they give no number for a particular maturity. We claim uniqueness only for the law of the exercise time. For the put this is the limiting law of the counted times, before maturity and with positive payoff. We do not know whether the rate \(\sqrt T\) in \eqref{eq:rate} is optimal.

All five theorems are proved in Lean 4 with Mathlib. The source record splits them into 10 exact claims, and each of the 10 is covered: one each for Theorems~\ref{thm:C1}, \ref{thm:C2} and~\ref{thm:C3}, three each for Theorems~\ref{thm:C4} and~\ref{thm:C7}, and one for the constant \(C\) as a share of the interest on the strike. The proof assumes no cited result. Strassen's theorem on the line is proved there as well. The Lean proof follows the argument above but replaces some steps. It obtains the redistribution from the greatest convex minorant of \(Q(t,\cdot)\) instead of differentiating \(A\) and \(B\), it writes \(V\) as an integral, it uses uniform grids with explicit errors instead of limits over partitions, and it checks the numerical facts in the kernel by other certificates than the script.

AI systems generated and checked this work, including the proofs, the Lean formalization and the text. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{American\allowbreak{}Put\allowbreak{}Premium\allowbreak{}Calibrated\allowbreak{}Near\allowbreak{}Expiry} ($1139$ public declarations axiom-checked in the sealed snapshot, plus $61$ generated lemmas; $1123$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 5/5 exact (automated check only). Witnesses (AmericanPutPremiumCalibratedNearExpiry/axioms.out): 1 of 1 binder-inhabitation check checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($31$ definitions, $5$ theorem signatures), $1$ of $1$ binder-inhabitation check checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/universal-exercise-law-american-puts-near-expiry}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:C1}: Parameters & Lean Kernel & \texttt{American\allowbreak{}Put\allowbreak{}Premium\allowbreak{}Calibrated\allowbreak{}Near\allowbreak{}Expiry.\allowbreak{}switch\_\allowbreak{}equations\_\allowbreak{}unique\_\allowbreak{}root} \\
Theorem~\ref{thm:C2}: The law is well defined & Lean Kernel & \texttt{American\allowbreak{}Put\allowbreak{}Premium\allowbreak{}Calibrated\allowbreak{}Near\allowbreak{}Expiry.\allowbreak{}exercise\_\allowbreak{}law\_\allowbreak{}well\_\allowbreak{}defined} \\
Theorem~\ref{thm:C3}: Largest reward & Lean Kernel & \texttt{American\allowbreak{}Put\allowbreak{}Premium\allowbreak{}Calibrated\allowbreak{}Near\allowbreak{}Expiry.\allowbreak{}gaussian\_\allowbreak{}optimal\_\allowbreak{}value} \\
Theorem~\ref{thm:C4}: Sharp stability & Lean Kernel & \texttt{American\allowbreak{}Put\allowbreak{}Premium\allowbreak{}Calibrated\allowbreak{}Near\allowbreak{}Expiry.\allowbreak{}gaussian\_\allowbreak{}sharp\_\allowbreak{}stability} \\
Theorem~\ref{thm:C7}: Largest premium and its exercise law & Lean Kernel & \texttt{American\allowbreak{}Put\allowbreak{}Premium\allowbreak{}Calibrated\allowbreak{}Near\allowbreak{}Expiry.\allowbreak{}calibrated\_\allowbreak{}upper\_\allowbreak{}exercise\_\allowbreak{}law} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.


\begin{thebibliography}{99}
\bibitem{karbach} Sven Karbach. \emph{Sharp upper bounds for Bermudan puts from European option smiles}. \url{https://arxiv.org/abs/2612.26498}.
\bibitem{hn} David Hobson, Anthony Neuberger. \emph{On the value of being American}. \url{https://arxiv.org/abs/1604.02269}.
\bibitem{hnput} David Hobson, Dominykas Norgilas. \emph{Robust bounds for the American put}. \url{https://arxiv.org/abs/1711.06466}.
\bibitem{hnbermudan} David Hobson, Dominykas Norgilas. \emph{Model-independent upper bounds for the prices of Bermudan options with convex payoffs}. \url{https://arxiv.org/abs/2503.13328}.
\bibitem{lim} Tongseok Lim. \emph{Optimal exercise decision of American options under model uncertainty}. \url{https://arxiv.org/abs/2310.14473}.
\bibitem{go} Ivan Guo, Jan Ob{\l}\'oj. \emph{Robust pricing and hedging of American options in continuous time}. \url{https://arxiv.org/abs/2510.05463}.
\bibitem{mis} Timur Misirpashayev. \emph{Constructive model-free lower bound for Bermudan options}. \url{https://arxiv.org/abs/2611.38922}.
\bibitem{bcs} Erhan Bayraktar, Alexander M. G. Cox, Yavor Stoev. \emph{Martingale optimal transport with stopping}. \url{https://arxiv.org/abs/1701.06231}.
\bibitem{liu} Zhouding Liu. \emph{Backward Monge martingales and the value of history: Exact calibration, dynamic decisions and sharp exercise bounds}. \url{https://doi.org/10.5281/zenodo.25233825}.
\bibitem{ktt} Sigrid K\"allblad, Xiaolu Tan, Nizar Touzi. \emph{Optimal Skorokhod embedding given full marginals and Az\'ema--Yor peacocks}. \url{https://doi.org/10.1214/16-aap1191}.
\bibitem{rtt} Alexandre Richard, Xiaolu Tan, Nizar Touzi. \emph{On the Root solution to the Skorokhod embedding problem given full marginals}. \url{https://arxiv.org/abs/1810.10048}.
\bibitem{bhj} Martin Br\"uckerhoff, Martin Huesmann, Nicolas Juillet. \emph{Shadow martingales -- a stochastic mass transport approach to the peacock problem}. \url{https://arxiv.org/abs/2006.10478}.
\bibitem{ma} Roland Mallier, Ghada Alobaidi. \emph{The American put option close to expiry}. Acta Mathematica Universitatis Comenianae 73 (2004), 161--174.
\bibitem{chen} Xinfu Chen, John Chadam. \emph{A mathematical analysis of the optimal exercise boundary for American put options}. \url{https://doi.org/10.1137/s0036141003437708}.
\bibitem{suzhang} Tie Su, Jingjing Zhang. \emph{Model-free boundaries of option time value and early exercise premium}. Working paper, July 2009. \url{https://moya.bus.miami.edu/~tsu/timevalue.pdf}. Archived copy: \url{https://web.archive.org/web/20100614193100id_/http://moya.bus.miami.edu/~tsu/timevalue.pdf}.
\bibitem{strassen} Volker Strassen. \emph{The existence of probability measures with given marginals}. \url{https://doi.org/10.1214/aoms/1177700153}.
\bibitem{lv} Lasse Leskel\"a, Matti Vihola. \emph{Conditional convex orders and measurable martingale couplings}. \url{https://arxiv.org/abs/1404.0999}.
\end{thebibliography}
\end{document}